\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs,longtable,array,calc}
\usepackage[hidelinks]{hyperref}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\newtheorem{theorem}{Theorem}
\title{One-jump counterexamples to third-order Hankel positivity for double Hoggatt transformations}
\author{Zackary Loevseth}
\date{27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For positive log-convex input sequences, double Hoggatt transformations preserve log-convexity by the theorem of Liu and Pei. We show that positivity of consecutive third-order Hankel determinants does not follow from the same input hypotheses, in every positive integer dimension. For every integer $d\ge1$ and real $2\le t\le4$, identical inputs $x_j=y_j=t^{(j-m)_+}$ with $m=\max(d,2)$ give a strictly negative third-order determinant at shift $2m-3$. The two successive-ratio values are $1$ and $t$. We prove the uniform statement by a normalized quadratic direction, analytic tail bounds, and finite exact polynomial certificates. A separately reconstructed direct determinant certificate supplies another check. We also give an exact finite census for dimensions $4,5,6$ and ten successive ratios in $\{1,2,4\}$. The examples do not contradict order-two log-convexity preservation and do not address preservation of higher-order positivity from inputs already having it.
\end{abstract}

\section{Introduction and statement}
For integer $d\ge1$ and $0\le k\le n$, define
\[
 H_d(n,k)=\prod_{i=0}^{d-1}\frac{\binom{n+i}{k}}{\binom{k+i}{k}}
 =\prod_{i=0}^{d-1}\frac{(n+i)!\,i!}{(k+i)!(n-k+i)!},\qquad
 z_n=\sum_{k=0}^{n}H_d(n,k)x_k y_{n-k}.
\]
For any nonnegative shift $s$ for which the five entries exist, write
\[
 \Delta_{d,s}=\det[z_{s+i+j}]_{0\le i,j\le2}.
\]
A positive sequence is log-convex if its successive ratios are nondecreasing, equivalently if its consecutive order-two Hankel minors are nonnegative. Liu and Pei~\cite[(1.2), (2.7), Corollary 2.2]{LP} prove that the two-input Hoggatt transform preserves log-convexity in every positive integer dimension. The question here is a derived strengthening of this result, not an open problem stated by those authors: must $\Delta_{d,s}$ be nonnegative under the same hypotheses? The answer is negative even in the restricted setting of identical inputs with only a single jump in the consecutive ratios.

One-input preservation and strong $q$-log-convexity concern two-factor inequalities~\cite{CS,Z1,Schubr}. For a single-input $q$-Narayana transformation, Zeng~\cite[\S 13, Proposition 13.1 and question (4), pp.~37--38]{Z2} exhibits failure of coefficientwise log-convexity even for constant input and asks about restrictions or normalization. That question in version~2 is separate from the third-order test here.

Wang and Zhu~\cite[Theorem 4.2 and Corollary 4.3]{WZ} give a preservation criterion for triangular convolutions of two Stieltjes moment sequences. Their criterion requires the row generating polynomials, evaluated at each fixed nonnegative argument, to form a Stieltjes moment sequence in the row index. It covers binomial convolution ($d=1$). Stieltjes moment sequences are infinitely log-convex~\cite[Theorem 2.3]{WZ}. The negative input minor reported below excludes our log-convex examples from that moment class.

Ordinary Hoggatt row sums (constant inputs), and their Stieltjes moment and higher log-convexity questions, form a distinct setting~\cite{MS,FZZ}. Indeed if $\mathcal L(z)_s=z_sz_{s+2}-z_{s+1}^2$, determinant condensation gives $\mathcal L^2(z)_s=z_{s+2}\Delta_{d,s}$. Our negative minor implies failure of the second iterate from merely log-convex inputs, but is compatible with the first-iterate preservation theorem. Neither does it refute a conjecture about the constant-input specialization.

\begin{theorem}\label{thm:uniform}
For every integer $d\ge1$ and every real $2\le t\le4$, let $m=\max(d,2)$ and define positive sequences
\[
 x_j=y_j=t^{(j-m)_+},\qquad (u)_+=\max(0,u),\quad j\ge0 .
\]
Then $\Delta_{d,2m-3}<0$ for the double Hoggatt transform.
\end{theorem}

The inputs have $x_0=y_0=1$ and ratios equal to 1 up to the breakpoint and $t$ thereafter. In particular $t=2$ gives a common two-value alphabet $\{1,2\}$ in every dimension. The last needed index is $2m+1$, which exceeds ten for some dimensions. The theorem does not assert an optimal interval in $t$.

\section{Finite counterexamples and enumeration}
First consider the separate finite problem with $d\in\{4,5,6\}$ and $0\le k\le n\le10$, $x_0=y_0=1$, and ten nondecreasing successive ratios from $\{1,2,4\}$ for each input. We examine $\Delta_{d,s}$ at each $s=0,\dots,6$.

Let \(x_n=y_n=4^{\max(0,n-3)}\) for \(0\le n\le10\). Both inputs start at 1 and have ratios \(1,1,1,4,4,4,4,4,4,4\). Thus they are positive and log-convex. They also extend with constant ratio 4 forever.

For the double transformation, direct integer arithmetic gives

{\def\LTcaptype{table} 
{\small \begin{longtable}[]{@{}rrrrrrr@{}}
\toprule\noalign{}
\(d\)
 & \(z_3\)
 & \(z_4\)
 & \(z_5\)
 & \(z_6\)
 & \(z_7\)
 & \(\Delta_{d,3}\)
 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
4 & 32 & 183 & 1572 & 22388 & 394304 & \(-412620320\) \\
5 & 44 & 316 & 3392 & 64640 & 1611968 & \(-4683779072\) \\
6 & 58 & 512 & 6752 & 167372 & 5729312 & \(-33593216160\) \\
\end{longtable}}
}

Here is a short way to check the table. Start each row at \(H_d(n,0)=1\), then use \[
 \frac{H_d(n,k)}{H_d(n,k-1)}
  =\prod_{i=0}^{d-1}\frac{n-k+1+i}{k+i},\qquad 1\le k\le n.
\] This follows by canceling successive binomial products. The rows are symmetric, as is clear after writing each factor in (2.7) as \((n+i)!\,i!/[(k+i)!(n-k+i)!]\). For example, at \(d=4,n=7\) the first half is \(1,210,5292,24696\). The sum is twice \(256+210\cdot64+5292\cdot16+24696\cdot4=197152\).

For a window \((a,b,c,f,g)\), the Hankel determinant is \[
      acg+2bcf-af^2-b^2g-c^3
       =\frac{(ac-b^2)(cg-f^2)-(bf-c^2)^2}{c}.
\] At \(d=4\) the three adjacent order-two minors are \(16815,1625820,118623344\). The last formula gives \(-412620320\). All three order-two minors are strictly positive in every row of the table. The order-three failure is consistent with Corollary 2.2 of the paper. Each negative determinant disproves the universal claim in its respective finite dimension without reliance on exhaustive search.

Even the smaller ratio set \(\{1,2\}\) suffices. With \(x_n=y_n=2^{\max(0,n-4)}\) the determinants at \(s=5\), in order \(d=4,5,6\), are \[
 -4594109091840,\quad -367010164915200,\quad -11315114246937600.
\] The five entries of each window are recorded in the companion evidence file input/witnesses.txt.

\subsection{Exact finite census}\label{exact-finite-census}

Each ratio word is uniquely specified by its multiplicities \(a,b,c\ge0,\ a+b+c=10\), giving \(\binom{12}{2}=66\) words. There are \(66^2=4356\) ordered pairs per dimension and shift. The seven shifts use precisely the available range \(0,\ldots,10\). The number of negative determinants is

{\def\LTcaptype{table} 
{\small \begin{longtable}[]{@{}rrrrrrrrr@{}}
\toprule\noalign{}
\(d\) & \(s=0\) & 1 & 2 & 3 & 4 & 5 & 6 & Total \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
4 & 0 & 15 & 4 & 195 & 107 & 365 & 414 & 1100 \\
5 & 0 & 1 & 0 & 41 & 26 & 175 & 153 & 396 \\
6 & 0 & 0 & 0 & 13 & 6 & 45 & 46 & 110 \\
\end{longtable}}
}

There are no zero determinants in the stipulated census. The 21 exact minima and attaining words are in output/minima.txt. The minimum for each d occurs at shift 6 and is attained by exactly the two orders of the indicated pair of ratio words.

{\def\LTcaptype{table} 
{\small \begin{longtable}[]{@{}rrcc@{}}
\toprule\noalign{}
\(d\) & Minimum & First word & Second word \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
4 & \(-7919678242466404761600\) & 2222244444 & 2222444444 \\
5 & \(-13724109267545727959040\) & 1111444444 & 2222244444 \\
6 & \(-1660577570779982714044416\) & 1111444444 & 2222244444 \\
\end{longtable}}
}

The Python census uses the original products and determinant expansion. The independent JavaScript census enumerates all \(3^{10}\) words, filters the nondecreasing ones, computes the rows by the ratio above and uses the adjacent-minor identity with exact division. Entire arrays of coefficients, transformed entries and determinants agree byte for byte. A third check uses the permutation expansion for each determinant. See the companion reproducibility archive for offline reproduction.

The all-dimension theorem proved in the next section uses a dimension-dependent shift and can require longer inputs; the preceding finite counterexamples are separate.

\section{Proof of Theorem \ref{thm:uniform}}
The following argument is the frozen author-side proof; the separately reconstructed direct certificate is in the appendix. All inequalities and algebraic coefficients are exact.
\subsection{Reduction to a quadratic form}\label{reduction-to-a-quadratic-form}

For \(d=1\) the five entries at shift 1 are \[
    2,\ 4,\ 2t+6,\ 2t^2+8t+6,\ 2t^3+10t^2+20t.
\] The determinant is \(-8t(t-1)^2\). Henceforth \(d=m\ge2\). All inputs are positive and log-convex because their ratios are nondecreasing.

The leading two-by-two block of the Hankel matrix is positive definite. Here we use the strict inequality already implicit in the proof of Liu and Pei's Corollary 2.2~\cite[pp. 3--5]{LP}. Indeed (2.4)--(2.6) and the last polynomial identity on p.~5 give, for \(n\ge1\), \[
 z_{n-1}z_{n+1}-z_n^2
 \ \ge\ z_{n-1}\frac{d-1}{n(n+d)}
              \sum_{k=1}^n H_d(n+1,k)x_k y_{n+1-k}>0 .
\] Use \(n=2d-2\). This source result only supplies the positive block.

Write \[
 h=H_d(2d,d),\quad p=\binom{3d}{d},\quad q=\binom{2d}{d},
 \quad \rho=p/q,\qquad Z_r=\frac{z_{2d+r}}{h\rho^r},\quad -3\le r\le1.
\] The normalized matrix \(M=(Z_{i+j-3})_{0\le i,j\le2}\) is the original matrix multiplied by \(\rho^3/h>0\) and multiplied by the positive diagonal matrix with entries \(\rho^{-i}\) on both sides. This preserves the determinant sign and positive definiteness of the leading block.

Set \[
 A=4t+24,\qquad B=5t+40,\qquad
 Q=(A,-B,16)\,M\,(A,-B,16)^{\mathsf T}.
\] It suffices to prove \(Q<0\). In fact, writing the leading block as \(P\), last column above the diagonal as \(b\) and bottom entry as \(c\), completing the square gives \[
 Q\ge 16^2(c-b^{\mathsf T}P^{-1}b),\qquad
 \det M=(\det P)(c-b^{\mathsf T}P^{-1}b).
\] The chosen vector is simply a certificate, with no extremality assumption.

\subsection{A common formula for the central terms}\label{a-common-formula-for-the-central-terms}

Define \(F(n)=\prod_{l=1}^n \binom{d+l-1}{d}\), including \(F(0)=1\). The factorial expression of (2.7) yields \(H_d(n,k)=F(n)/(F(k)F(n-k))\), since each step of the numerator factorial product contributes \(d!\binom{d+l-1}{d}\), and the powers of \(d!\) cancel. For \(a=1,2\) and \(ad+k\ge0\) put \[
 \Phi_a(k)=\frac{F(ad+k)}{F(ad)\binom{ad+d}{d}^{\,k}}.
\] Consecutive factors in \(F\) have ratio \(1+d/l\) between indices \(l\) and \(l+1\), giving \[
 \Phi_a(k)=
 \begin{cases}
 \displaystyle\prod_{\ell=1}^{k-1}
     \left(\frac{(a+1)d+\ell}{ad+\ell}\right)^{k-\ell},& k\ge0,\\[4pt]
 \displaystyle\prod_{\ell=k+1}^{0}
     \left(\frac{(a+1)d+\ell}{ad+\ell}\right)^{\ell-k},& k<0 .
 \end{cases}
\] Empty products equal one. Substituting \(k=d+j\) in the defining convolution gives \[
 Z_r=\sum_{j=-d}^{d+r}
 \frac{\Phi_2(r)}{\Phi_1(j)\Phi_1(r-j)}\,t^{j_++(r-j)_+}.                 \tag{1}
\] Terms for \(j\) and \(r-j\) agree. Sum only \(j\ge\lceil r/2\rceil\) with multiplicity two except for a singleton at \(2j=r\).

\subsection{Uniform bound on omitted tails}\label{uniform-bound-on-omitted-tails}

Assume \(d\ge7\). Let \(Z_r^*\) keep just \(\lceil r/2\rceil\le j\le4\) with the preceding multiplicities. All retained terms exist, even for \(d=7,r=-3\). Write \(Q^*\) for \(Q\) formed with these entries.

For \(5\le j\le d+r\) one has \(j\le d+1\) and \(r-j<0\). Consequently \[
 \Phi_1(j)\ge(3/2)^{\binom j2},\qquad
 \Phi_1(r-j)\ge2^{\binom{j-r+1}2}.
\] The positive shifts in the first product are at most d and the shifts in the second are nonpositive. Also \(\Phi_2(-3)\le64,\ \Phi_2(-1)=3/2,\ \Phi_2(1)=1\). The first bound uses six factors at most two.

The coefficients of \(Z_{-2}, Z_0\) in \(Q\) are negative. Discard their omitted contributions for an upper bound. For the other three positions let \(K_r\) be the respective upper bounds on \(\Phi_2(r)\) just given. A majorant for the j-th omitted term, counting both sides, is \[
  L_j=\frac{2K_r 4^j}{(3/2)^{\binom j2}2^{\binom{j-r+1}2}}.
\] Its successive ratios \(4/[(3/2)^j 2^{j-r+1}]\) decrease. The geometric upper bound \(L_5/(1-L_6/L_5)\) and the maximum coefficients of the three entries are

{\def\LTcaptype{table} 
{\small \begin{longtable}[]{@{}rrr@{}}
\toprule\noalign{}
\(r\) & Tail bound & Coefficient bound \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(-3\) & \(1/30201984\) & \(A^2\le1600\) \\
\(-1\) & \(1/39204\) & \(B^2+32A\le4880\) \\
1 & \(2048/58077\) & \(256\) \\
\end{longtable}}
}

It follows by adding the three products that \[
 Q-Q^*\le\frac{124897710871}{13647049614}<10.                          \tag{2}
\]

\subsection{Verifiable finite sign calculation}\label{verifiable-finite-sign-calculation}

Use \(U=1+v,\ T=2+4v,\ t=T/U\) for \(v\ge0\). This covers \([2,4)\). The endpoint 4 is checked by the highest coefficient in \(v\) after multiplying by the relevant power of \(U\).

\textbf{Small d.} For \(2\le d\le6\) form \[
                 S_d(v)=h p q^3 U^{d+3}\,Q.
\] This is an integer polynomial. In a matrix entry indexed by \(r\), multiplication by \(hpq^3\) leaves \(p^{1-r}q^{3+r}z_{2d+r}\). The power of t in a convolution term is at most \(d+1\), and the test vector is linear in t. All \(d+4\) coefficients, including the leading one, are negative. The largest in each row of output/small.txt is

{\def\LTcaptype{table} 
{\small \begin{longtable}[]{@{}rr@{}}
\toprule\noalign{}
\(d\) & Largest coefficient \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
2 & \(-4644864\) \\
3 & \(-34828859392\) \\
4 & \(-1812940547840000\) \\
5 & \(-538021866003057160704\) \\
6 & \(-851736519851683050958012416\) \\
\end{longtable}}
}

\textbf{All larger d.} Let \(w=d-7\). Use the positive common denominator \[
 D(d)=\prod_{\ell=-6}^3 (2d+\ell)^{b_\ell},\qquad
 (b_{-6},\ldots,b_3)=(1,2,3,4,6,8,10,3,2,1).
\] These exponents dominate the denominator powers of the terms in (1) kept for each r. In fact, in the product formulas the denominator factors come from \(\Phi_2(r)\) and the reciprocals of \(\Phi_1(j),\Phi_1(r-j)\). Within each r the largest at each shift are covered by taking \(j=4,r=-3\). Each quotient has the same numerator and denominator degrees. Thus \[
          P(w,v)=D(7+w)\,U^6 (Q^*+10)
\] has degree at most 40 in w and 6 in v, since the retained powers of t are at most 4.

All 287 coefficients (41 powers of \(w\) by seven powers of \(v\)) are strictly negative. The seven column maxima in output/large.txt, in ascending order of the power of v, are \[
\begin{array}{rrr}
 -19079995031552 & -206817153826816 & -741640711993344\\
 -1271928799477760 & -1145362245697536 & -521740440240128\\
 -94401064304640
\end{array}
\] so \(Q^*+10<0\) throughout the stated range, including \(v\to\infty\) after dividing by \(U^6\). Equation (2) gives \(Q<0\).

\textbf{How to verify the coefficients.} Each file row begins with d for the small table or the power of w for the large table, followed by coefficients in increasing powers of v. Two distinct checks are provided.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  In code/extension.py a product is expanded by ordinary convolution. For each \(i,j=0,1,2\) put \(r=i+j-3\). For each retained term with exponent e of t, multiply its cleared coefficient by the corresponding multiplicity and \[
      V_i V_j T^e U^{4-e},\qquad V=(32+40v,-50-60v,16+16v).
  \] For the large table, clearing means starting with the powers in \(D(d)\), adding signed exponents from (1), checking all are nonnegative and multiplying the resulting linear factors at \(d=7+w\). Add \(10D(d)U^6\) once. For the small table use the original full convolution and \(U^{d+1-e}\) in place of \(U^{4-e}\), with the scale for \(S_d\).
\item
  code/check-extension.js checks every coefficient sign and proves both table identities independently by evaluation. It uses factorials in (2.7), without the \(\Phi\) formula. For the large table it keeps precisely terms with \(\max(k,n-k)\le d+4\) and compares on the grid \(d=7,\ldots,47,\ v=0,\ldots,6\) after clearing positive factors. Polynomials of the degree bounds above agreeing at these \(41\cdot7\) points are identical, by the univariate root bound applied twice. Each small table row is checked at \(v=0,\ldots,d+3\) by the same argument. The degree and tail bounds are essential for the infinite conclusion.
\end{enumerate}

This proves the all-dimension theorem. The finite polynomial sign calculation uses exact integer coefficients and an independent verifier, with offline reproduction available in the companion evidence archive.

\section*{Discussion and limits}
Every input in Theorem~\ref{thm:uniform} has its own five-entry window $(1,1,1,t,t^2)$ starting at $m-2$, with determinant $-(t-1)^2$. Thus the inputs themselves do not have third-order Hankel positivity, and there is no conclusion here about preservation from Stieltjes moment inputs. No higher-order or arbitrary noncontiguous minor result follows. At $t=1$, outside the asserted parameter interval, the proposed strict inequality fails: the $d=1$ determinant is zero and the $d=2$ determinant is $+4$. No optimality in the interval or shift is claimed.

The transformation in~\cite{Schubr} (edition~1) uses one input and polynomial weights. This is distinct from the double transformation and from claims involving constant-input row-sum moments.

\appendix
\section{Independent certificate}
The independent mathematical review reproduced the original proof and supplied a second direct determinant proof for the same family. It does not use either a quadratic direction or the order-two theorem. It is presented here to distinguish the two exact checks rather than to claim a second discovery.
\subsection{Direct determinant certificate}\label{direct-determinant-certificate}

Let \(d\ge1\) be integral, \(2\le t\le4\) real, \(m=\max(d,2)\) and \(x_k=y_k=t^{(k-m)_+}\). The inputs are positive and log-convex, with a single jump in successive ratios. The separate independent reviewer supplied the following proof of the same statement: \[
                 \Delta_{d,\,2m-3}<0 .
\] The last required index is \(2m+1\). For \(d=5,6\) this family extends beyond Q466.

Use homogeneous variables \(U=a+b,\ T=2a+4b,\ t=T/U\), where \(a,b\ge0\) and \(U>0\). Setting \(a=1,\ b=v\) gives the stored coefficients in increasing powers of \(v\). At \(a=0\) the highest coefficient gives the sign at \(t=4\). This convention will apply to every table.

\subsubsection{Direct small dimensions}\label{direct-small-dimensions}

For \(1\le d\le6\) evaluate each entry as \[
 Y_n=\sum_{k=0}^n H_d(n,k)T^e U^{m+1-e},\qquad e=\max(0,k-m,n-k-m).
\] The endpoints of the window imply \(n\le2m+1\), so the two positive parts cannot both be nonzero and \(e\le m+1\). This gives \(Y_n=U^{m+1}z_n\). All 90 coefficients of the six homogeneous determinants, of degrees \(3(m+1)\), are strictly negative, with largest coefficient \(-16\). See direct small table (independent review evidence/direct-small.txt). For \(d=1\) the five entries before scaling are \(2,4,2t+6,2t^2+8t+6,2t^3+10t^2+20t\). The determinant is \(-8t(t-1)^2\).

\subsubsection{Normalization and exact retained terms}\label{normalization-and-exact-retained-terms}

Now \(d\ge7,\ m=d\). Set \[
 p=\binom{3d}d,\quad q=\binom{2d}d,\quad \rho=p/q,\quad h=H_d(2d,d),
 \qquad Z_r=\frac{z_{2d+r}}{h\rho^r},\quad -3\le r\le1.
\] The matrix \((Z_{i+j-3})\) is \(\rho^3/h\) times a diagonal congruence of the target Hankel matrix by \(\mathrm{diag}(1,\rho^{-1},\rho^{-2})\). Its determinant is \(\rho^3/h^3\) times the original, a positive scale.

For offsets \(i,j\ge-d\) define \[
 C(i,j)=\frac{H_d(2d+i+j,d+i)}{h\rho^{i+j}},\qquad
 R_A(u)=\frac{\binom{(A+1)d+u}{d}}{\binom{(A+1)d}{d}} .
\] Canceling the factorials along a vertical step and along a fixed row gives \[
 C(0,0)=1,\quad
 \frac{C(0,y+1)}{C(0,y)}=\frac{R_2(y)}{R_1(y)},\qquad
 \frac{C(j+1,r-j-1)}{C(j,r-j)}=\frac{R_1(r-j-1)}{R_1(j)} .
\] In these steps use \(R_A(0)=1\) and \[
 R_A(u)/R_A(u-1)=((A+1)d+u)/(Ad+u).
\] These recurrences give every retained weight directly. They also provide a check of the original product formula by a different route.

The full \(Z_r\) sums \(C(j,r-j)t^{\max(0,j,r-j)}\) over \(-d\le j\le d+r\). Keep exactly \(r-4\le j\le4\), calling this sum \(L_r\). At \(d=7,r=-3\) both endpoints are valid and the omitted tail is empty. The 50 terms over all five rows are kept individually. Let \(E_r\) be the sum of the two retained edge terms, \(j=r-4\) and \(j=4\).

\subsubsection{Independent bound on both tails}\label{independent-bound-on-both-tails}

Each step outwards on the right from \(j\ge4\), when there is a next term, multiplies the summand by \[
 t\frac{R_1(r-j-1)}{R_1(j)}
 \ \le\ \eta_r:=4(11/18)^4\,2^{r-5}<1 .
\] Indeed \(R_1(-s)\le2^{-s}\) for \(0\le s\le d\) by the consecutive ratios at nonpositive shifts. Also \(R_1(j)\ge R_1(4)\ge(18/11)^4\), using the minimum factor at \(d=7,u=4\) for the first four positive shifts. The left tail has the same bound by reflection. Hence \[
 L_r\le Z_r\le B_r:=L_r+\beta_r E_r,\qquad
 \beta_r=\eta_r/(1-\eta_r)=\frac{11^4}{18^4\,2^{3-r}-11^4}.
\]

\subsubsection{Direct upper bound on the determinant}\label{direct-upper-bound-on-the-determinant}

For a five-vector \(X\), indexed from \(-3\) through 1, write \[
 F(X)=X_{-3}X_{-1}X_1+2X_{-2}X_{-1}X_0,\qquad
 G(X)=X_{-3}X_0^2+X_{-2}^2X_1+X_{-1}^3.
\] Both are increasing in the nonnegative entries. Thus \[
 \det(Z_{i+j-3})=F(Z)-G(Z)\le F(B)-G(L).
\] This argument uses neither a quadratic direction nor an order-two theorem.

For exact computation put \[
 D(d)=\prod_{\ell=-6}^{3}(2d+\ell)^{b_\ell},\qquad
 (b_{-6},\ldots,b_3)=(1,2,3,4,6,8,10,3,2,1).
\] To verify the denominator, start a signed exponent list at zero for each of the 50 weights. Walk vertically from \((0,0)\) to \((0,r)\) and then horizontally to \((j,r-j)\) using the displayed step ratios or their inverses. Expand each \(R_A(u)\) using its consecutive ratios. Take the largest deficit at each linear factor over all 50 lists. This gives precisely the displayed exponents, with sum 40. Each step is a quotient of equal-degree products. All factors used in the resulting denominator are positive. Thus \(D U^4 L_r\) and \(D U^4 E_r\) have degree at most 40 in \(w=d-7\) and homogeneous degree 4 in \(a,b\).

Let \(K\) be the least common multiple of the five positive denominators \(18^4 2^{3-r}-11^4\). The explicit polynomial \[
             (K D U^4)^3 [F(B)-G(L)]
\] has degree at most 120 in \(w\) and homogeneous degree 12 in \(a,b\). All \(121\cdot13=1,573\) integer coefficients are strictly negative. The large direct table (independent review evidence/direct-large.txt) is indexed by the power of \(w\), with powers of \(b\) increasing from 0 to 12 at \(a=1\). The verification procedure below checks every coefficient. Since \(w\ge0\) and \(a,b\) are nonnegative with \(a+b>0\), the row at \(w^0\) alone is strictly negative and all other contributions are nonpositive. This completes the direct proof.
\subsection{Independent verifier and diagnostic checks}\label{independent-verifier-and-diagnostic-checks}

The independent reviewer's generator (code/certificates.py) implements the signed linear-factor steps above, checks denominator coverage, and uses exact polynomial arithmetic. In the companion independent review evidence, each output row begins with d for the small files or the power of w for the large files. All following values are in ascending powers of v. The direct and original coefficients use the same substitution but different polynomials.

The independent standalone verifier (code/verify.py) reads the tables and tests every sign and degree. It imports neither the generator nor the original archive code. For each concrete row it forms \(A_i=(i+d)!/i!\) and uses \(H(k+1)=H(k)A_{n-1-k}/A_k\) starting at 1. It truncates by \(\max(k,n-k)\le d+4\), taking the difference with cutoff \(d+3\) for the edge. It checks the direct bound by forming the determinant via Newton's trace identity \[
 6\det M=(\mathrm{tr}M)^3-3\mathrm{tr}M\,\mathrm{tr}(M^2)+2\mathrm{tr}(M^3)
\] and adding the two positive-monomial increments. It evaluates the original quadratic form from the nine matrix entries.

For homogeneous degree \(N\) in \(a,b\), compare at \((1,j)\) for \(j=0,\ldots,N-1\) and at \((0,1)\). The last equality fixes the highest coefficient, leaving degree at most \(N-1\) with \(N\) distinct roots. For the large tables repeat this at \(w=0,\ldots,40\) or \(0,\ldots,120\) as appropriate. The univariate root bound applied again proves identical polynomials. Thus the 327 original and 1,663 direct evaluations certify every coefficient. Degree bounds and the analytic tail arguments are essential.

\subsubsection{Scope and diagnostics}\label{scope-and-diagnostics}

The independent reviewer's separate 635 evaluations used full rows for every \(1\le d\le127\) and \(t=2,5/2,3,7/2,4\). They are diagnostics. At \(t=1\), outside the theorem, \(d=1\) gives zero and \(d=2\) gives \(+4\). This rules out extending the same strict statement to include 1. No optimal interval is claimed.

Every one-jump input in the theorem has its own window \((1,1,1,t,t^2)\) starting at \(m-2\), with determinant \(-(t-1)^2\). Thus the examples do not decide preservation from inputs already possessing order-three Hankel positivity or Stieltjes moment representations. These signs do not address arbitrary higher minors or constant-input conjectures.

\section*{Computational verification}
The companion author evidence archive contains Python and JavaScript exact-integer programs, the finite census, and the original polynomial coefficient tables, with their checksums and offline replay instructions. The independent archive contains separately generated coefficients, direct determinant and original proof verifiers, and a fresh independently implemented census. The original and independent census arrays matched byte-for-byte in the archived audit: 91,476 third-order determinants and all 21 exact minima, with 1,606 negatives and no zeros. All 117,612 adjacent order-two minors checked were positive. The exact finite polynomial coefficients and degree bounds in both proofs are verified by their full interpolation grids as described above; the full-row diagnostics do not supply the proof for unbounded $d$. The computation is not formal proof-assistant verification. The source package for this manuscript contains the TeX files only.

\section*{Use of AI tools}
I designed the AI orchestration, including the instructions and verification steps used throughout the research. OpenAI's GPT developed the one-jump construction, the uniform proof and exact polynomial certificates. Separate AI-assisted verification reconstructed a direct determinant proof and independently reproduced the census. AI tools also assisted in preparing the mathematical code and manuscript.

\section*{Lean companion}
A scoped Lean 4 companion contains 20 named theorem statements. Exact finite branches, tail bounds, and conditional determinant reductions are covered; the normalized factorial identity, clearing correspondence, and full all-dimensional determinant theorem are not formalized. The exact public \href{https://github.com/ZackaryLoevseth/q466-hoggatt-hankel-lean/tree/6010097e47e180d7236f8a8af939572068f5a850}{Lean source} and \href{https://github.com/ZackaryLoevseth/q466-hoggatt-hankel-lean/actions/runs/52151745166}{independent mechanical preflight run} are available. This companion verifies only its stated Lean components, not the entire manuscript.

\end{document}